\documentclass[12pt,a4paper,reqno]{amsart}
\allowdisplaybreaks
\usepackage{amssymb,amsfonts,amsthm,latexsym,enumerate,url,cases}
\numberwithin{equation}{section}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{listings}
\usepackage{booktabs}
\usepackage{placeins}
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue}
\def\N{{\mathbb N}}

\def\cP{{\mathcal P}}

\def\cA{{\mathcal A}}
\def\cC{{\mathcal C}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}{Lemma}[section]
\newtheorem{problem}{Problem}[section]
\newtheorem{corollary}{Corollary}[section]

\theoremstyle{definition}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{}{}{}
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\patchcmd{\section}{\scshape}{}{}{}
\makeatother

\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\eps}{\varepsilon}
\newcommand{\ud}{\overline d}
\newcommand{\ld}{\underline d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Sarkozy}{S\'ark\"ozy}

\title[On Problem 24 of S\'ark\"ozy's list]{On Problem 24 of S\'ark\"ozy's list}
\author[Y. Ding]{Yuchen Ding}
\address{(Yuchen Ding$^{1,2}$) $^1$School of Mathematics, Yangzhou University, Yangzhou 225002, People's Republic of China}
\address{$^2$HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest, Pf. 127, H-1364 Hungary}
\email{ycding@yzu.edu.cn}

\author[H. Liu]{Honghu Liu}
\address{(Honghu Liu) School of Mathematics, Yangzhou University, Yangzhou 225002, People's Republic of China}
\email{3248952439@qq.com}
\date{}

\begin{document}

\begin{abstract}
Let $\cA$ be an infinite set of positive integers and let $d(\cA,n)$ be the
number of divisors of $n$ belonging to $\cA$. In 2001, \Sarkozy\ asked
whether the sets of positive integers $n$ satisfying $d(\cA,n)<d(\cA,n+1)$
and $d(\cA,n)>d(\cA,n+1)$, respectively, are both of positive lower
asymptotic density. In this article, we give a negative answer to this
problem. In fact, we construct an infinite set $\cA$ for which both
sets, as well as the set of $n$ with $d(\cA,n)=d(\cA,n+1)$, have upper
asymptotic density one.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\N$ be the set of positive integers. For $\cA\subseteq\N$ and
$n\in\N$, let
\[
 d(\cA,n)=|\{a\in\cA:a\mid n\}|.
\]
In Section 4 of his 2001 problem list, \Sarkozy~\cite[Problem 24]{Sa}
posed the following problem.

\begin{problem}\label{problem}
Is it true that for every infinite set $\cA\subseteq\N$, the sets of
positive integers $n$ satisfying
\[
 d(\cA,n)<d(\cA,n+1)\quad\text{and}\quad d(\cA,n)>d(\cA,n+1),
\]
respectively, are both of positive lower asymptotic density?
\end{problem}

Two other problems of \Sarkozy~\cite[Problems 25 and 26]{Sa} concerning
$d(\cA,n)$ were answered affirmatively by Z\'abr\'adi~\cite[Corollaries 7
and 8]{Za}. In particular, for any infinite set $\cA\subseteq\N$ and
any given $B>0$, there are infinitely many integers $n\ge2$ such that
\[
 d(\cA,n)>B+\max\{d(\cA,n-1),d(\cA,n+1)\}.
\]
See also Ding~\cite[Theorem 4]{Di}. Thus both sets in Problem~\ref{problem}
are infinite.

For a set $\cA\subseteq\N$, denote by $\ud(\cA)$ and $\ld(\cA)$ its upper
and lower asymptotic densities, respectively. If $\ud(\cA)=\ld(\cA)$,
we denote their common value by $d(\cA)$.

It is easy to see that both sets in Problem~\ref{problem} have positive
lower asymptotic density if, for some positive integer $M$,
\begin{equation}\label{sum}
 C=\sum_{\substack{a\in\cA\\(a,M)=1}}\frac1a<\infty.
\end{equation}
Indeed, choose an integer $k>4C+1$ and let $Q$ be the least common multiple
of $M$ and the first $k$ elements of $\cA$. Then $d(\cA,Qn)\ge k$ for
all $n\in\N$. If $a\mid Qn\pm1$, then $(a,Q)=1$. Thus, for either choice of the sign,
the corresponding $n$ lie in one residue class modulo $a$. Hence
\[
 \sum_{n\le x}\big(d(\cA,Qn-1)+d(\cA,Qn+1)\big)
 \le 2\sum_{\substack{a\in\cA,\ a\le Qx+1\\(a,M)=1}}
          \left(\frac{x}{a}+1\right)
 \le 2Cx+o(x),
\]
since by \eqref{sum} the number of terms in the last sum is $o(x)$.
It follows that for at least $x/2$ positive integers $n\le x$, provided
that $x$ is sufficiently large, both $d(\cA,Qn-1)$ and $d(\cA,Qn+1)$
are less than $d(\cA,Qn)$. So each of the two lower asymptotic densities
is at least $1/(2Q)$.

We shall show that in general the answer to Problem~\ref{problem}
is negative.

\begin{theorem}\label{main}
There exists an infinite set $\cA\subseteq\N$ such that for any $R\ge1$ we have
\begin{equation}\label{both}
 \begin{aligned}
 \ud\big(\{n\in\N:d(\cA,n+1)>R(1+d(\cA,n))\}\big)&=1,\\
 \ud\big(\{n\in\N:d(\cA,n)>R(1+d(\cA,n+1))\}\big)&=1.
 \end{aligned}
\end{equation}
\end{theorem}

\begin{corollary}\label{zero}
There exists an infinite set $\cA\subseteq\N$ for which both sets in
Problem~\ref{problem} have lower asymptotic density zero.
\end{corollary}

Corollary~\ref{zero} follows immediately from Theorem~\ref{main}, since
the two sets in Problem~\ref{problem} are disjoint.

For the set $\cA$ in Theorem~\ref{main}, each of the two sets in
Problem~\ref{problem} has lower asymptotic density zero. One may ask
whether their union can also have lower asymptotic density zero. The
following theorem gives an affirmative answer to this question.

\begin{theorem}\label{equality}
The set $\cA$ in Theorem~\ref{main} can be chosen in such a way that
\[
 \ud\big(\{n\in\N:d(\cA,n)=d(\cA,n+1)\}\big)=1.
\]
\end{theorem}

Recall that a set of positive integers is called primitive if no two
distinct elements of the set divide one another. We also have the
following result.

\begin{theorem}\label{primitive}
There exists an infinite primitive set $\cA$ of squarefree integers
with $d(\cA)=0$ such that \eqref{both} holds for every $R\ge1$.
\end{theorem}

\section{Auxiliary lemmas}\label{sec:lemmas}

To prove Theorem~\ref{main}, we shall make use of the following lemma.
Let $\{u\}$ and $\|u\|$ denote the fractional part of $u$ and the distance
from $u$ to the nearest integer, respectively.

\begin{lemma}\label{order}
Let $0<\eps<1/10$ and let $L>\eps^{-2}$ and $y\ge1$ be given integers.
For arbitrarily large positive integers $x$, there is a function
$f:\N\longrightarrow\{0,1,\ldots,L-1\}$ such that
\begin{equation}\label{small}
 f(n/m)=f(n)\qquad(m\mid n,\ m\le y)
\end{equation}
holds simultaneously for all the indicated $m$ with at most $2\eps x$
exceptions $n\le x$, and
\begin{equation}\label{orderup}
 f(n)<f(n+1)
\end{equation}
holds with at most $2\eps x$ exceptions $n<x$. The same assertion holds if
the inequality in \eqref{orderup} is reversed.
\end{lemma}

\begin{proof}
By the pigeonhole principle, there are arbitrarily large positive
integers $t$ such that
\begin{equation}\label{approx}
 \|t\log m\|<\frac{\eps}{L}\qquad(1\le m\le y).
\end{equation}
In fact, on dividing $[0,1)^y$ into finitely many cubes of side length
less than $\eps/L$, we see that one of them contains the points
$(\{j\log m\})_{1\le m\le y}$ for infinitely many $j\in\N$. Taking differences of their indices gives \eqref{approx}.

Put $x=Lt$. Since
\[
 \int_0^1\big|\{n\le x:\|L(t\log n+\alpha)\|\le\eps\}\big|\,d\alpha
 =2\eps x,
\]
we can choose $\alpha\in[0,1)$ such that $\|L(t\log n+\alpha)\|>\eps$
for all but at most $2\eps x$ integers $n\le x$. Let
\[
 f(n)=\lfloor L\{t\log n+\alpha\}\rfloor.
\]
For each $n$ outside the exceptional set, the distance from $\{t\log n+\alpha\}$ to either end
of the interval $[f(n)/L,(f(n)+1)/L)$ is greater than $\eps/L$.
Thus \eqref{small} follows from \eqref{approx}.

For $1\le n<x$ we have
\[
 t\log(n+1)-t\log n\ge\frac{t}{n+1}\ge\frac1L.
\]
Hence \eqref{orderup} holds if
$\lfloor t\log(n+1)+\alpha\rfloor=\lfloor t\log n+\alpha\rfloor$.
Since $t\log n+\alpha$ increases with $n$, for $\eps x\le n<x$ the
two integers differ for at most $t\log(1/\eps)+1<\eps x$ values of $n$
when $t$ is sufficiently large. This proves the second assertion.
For the last one, it suffices to replace $f(n)$ by $L-1-f(n)$.
\end{proof}

For any integer $b>1$, let $P^-(b)$ be the least prime factor of $b$.
For integers $x>y\ge z\ge2$, put
\[
 \cB=\cB(x,y,z)=
 \left\{b\in\N:\frac xy\le b\le x,\ P^-(b)>\max\left\{z,\frac xb\right\}\right\}.
\]
The condition $bP^-(b)>x$ is closely related to a construction of
Schinzel and Szekeres~\cite[pp.~228--229]{SS}, who considered the
minimal elements, with respect to divisibility, of the set of integers
$2\le b\le x$ with $bP^-(b)\ge x$.

Suppose that $b_1,b_2\in\cB$, $b_1<b_2$ and both $b_1,b_2$ divide
$n\le x$. Since
\[
 \frac{n}{b_2}\le\frac{x}{b_2}<\frac{x}{b_1}<P^-(b_1),
\]
we have $(b_1,n/b_2)=1$ and hence $b_1\mid b_2$. Thus, if
$b_1<\cdots<b_\ell$ are all the divisors of $n$ belonging to $\cB$, then
\begin{equation}\label{rank}
 d(\cB,b_i)=i\qquad(1\le i\le\ell).
\end{equation}

The proofs of Theorems~\ref{equality} and~\ref{primitive} make use of
the following lemma.

\begin{lemma}\label{large}
Let $z\ge2$ and $k\ge1$ be given integers and let $0<\eps<1/10$.
There exists an integer $y\ge z$ such that for all sufficiently large
integers $x$, we have $d(\cB(x,y,z),n)\ge k$ for all but at most
$3\eps x$ positive integers $n\le x$.
\end{lemma}

\begin{proof}
For $u\ge2$ let $s_u(n)$ be the greatest divisor of $n$ all of whose
prime factors do not exceed $u$. We first show that for any given integer
$w\ge2$ and any $\delta>0$, there exists an integer $v>w$ such that
\begin{equation}\label{some}
 w<s_u(n)\le\eps u\quad\text{for some integer }u\in(w,v]
\end{equation}
except for a set of integers $n$ of density less than $\delta$.

Let $\cG_v$ be the set of $n$ for which \eqref{some} fails.
For each fixed $u$ and $s\le\eps u$, the equality $s_u(n)=s$ holds
if and only if $n=sm$ with $(m,\prod_{p\le u}p)=1$. Hence $\cG_v$
is periodic. For $t>v$, we have $s_u(s_t(n))=s_u(n)$ for $u\le v$.
Consequently $n\in\cG_v$ if and only if $s_t(n)\in\cG_v$. In particular,
for any integer $t>v$,
\begin{align*}
 d(\cG_v)-d(\cG_t)
 &\ge d\big(\{n\in\cG_v:w<s_t(n)\le\eps t\}\big)\\
 &=\prod_{p\le t}\left(1-\frac1p\right)
   \sum_{\substack{w<s\le\eps t\\s\in\cG_v}}\frac1s.
\end{align*}
For fixed $v$, the last sum is $d(\cG_v)\log t+O_{v,w,\eps}(1)$ by
periodicity. Since $\cG_{v+1}\subseteq\cG_v$, the limit
$\lambda=\lim_{v\to\infty}d(\cG_v)$ exists. Letting $t$ tend to infinity
and using Mertens' formula, we get
\[
 d(\cG_v)-\lambda\ge e^{-\gamma}d(\cG_v),
\]
where $\gamma$ is Euler's constant. Letting $v$ tend to infinity gives
$\lambda=0$, proving our assertion.

Taking $\delta=\eps/k$, we choose successively
$z=y_0<y_1<\cdots<y_k=y$ so that \eqref{some} holds with $w=y_{i-1}$
and $v=y_i$ outside a set of density less than $\eps/k$ for each
$1\le i\le k$. For all sufficiently large $x$, at most $2\eps x$
integers $n\le x$ fail one or more of these $k$ conditions.
For each remaining $n\ge\eps x$, choose a corresponding $u_i$ in
$(y_{i-1},y_i]$. The integers $s_{u_i}(n)$ are distinct, since
$y_{i-1}<s_{u_i}(n)\le\eps u_i<y_i$. Putting $b_i=n/s_{u_i}(n)$,
we get
\[
 \frac{x}{b_i}=\frac{x}{n}s_{u_i}(n)\le u_i\le y,\qquad
 P^-(b_i)>u_i>z.
\]
This gives $k$ distinct divisors $b_i$ of $n$ belonging to $\cB(x,y,z)$
and completes the proof.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{sec:main}

\begin{proof}
Let $D$ be a positive integer and let $\cF\subseteq\{1,\ldots,D\}$.
Given $R\ge1$ and $0<\eps<1/100$, we shall find arbitrarily large
integers $x$ and nonempty sets $\cC\subseteq(D,x]$ of integers such
that, for all but at most $12\eps x$ positive integers $n<x$,
\begin{equation}\label{increase}
 d(\cF\cup\cC,n+1)>R\big(1+d(\cF\cup\cC,n)\big).
\end{equation}

Let $L>\eps^{-2}$ be an integer. We first choose positive integers
$1=y_0<y_1<\cdots<y_{L-1}$ such that the inequalities
\begin{equation}\label{manyp}
 |\{p:p\mid n,\ p\le\eps y_j\}|>R(1+|\cF|+y_{j-1})
 \qquad(1\le j<L)
\end{equation}
hold simultaneously outside a set of density less than $\eps$.
Here and below $p$ denotes a prime number.

In fact, for any finite nonempty set $\cP$ of primes, put
\[
 W(n)=|\{p\in\cP:p\mid n\}|,\qquad
 M=\sum_{p\in\cP}\frac1p,\qquad Q=\prod_{p\in\cP}p.
\]
By the Chinese remainder theorem,
\[
 \frac1Q\sum_{n=1}^Q(W(n)-M)^2
 =\sum_{p\in\cP}\frac1p\left(1-\frac1p\right)\le M.
\]
It follows that
\begin{equation}\label{var}
 d\big(\{n\in\N:|W(n)-M|\ge M/2\}\big)\le\frac4M.
\end{equation}
Since $\sum_p1/p$ diverges, after $y_{j-1}$ has been chosen, we can
take $y_j$ so large that the exceptional set for the $j$th inequality
in \eqref{manyp} has density less than $\eps/L$.

We now apply Lemma~\ref{order} with $y=y_{L-1}$. Since $y_1,\ldots,y_{L-1}$
are already fixed, we may take $x$ so large that $x/y>D$ and at most
$2\eps x$ integers $n\le x$ fail to satisfy \eqref{manyp}. With $f$
given by Lemma~\ref{order}, put
\[
 \cC=\left\{a\in\N:\frac{x}{y_{f(a)}}\le a\le x\right\}.
\]
Note that $x\in\cC$ and $\cC\subseteq(D,x]$. We claim that for any
$n\le x$ satisfying \eqref{small},
\begin{equation}\label{count}
 d(\cC,n)=\left|\left\{m:m\mid n,\ m\le\frac nx y_{f(n)}\right\}\right|.
\end{equation}
Indeed, if $a\in\cC$ and $a\mid n$, then $m=n/a\le y$ and hence
$f(a)=f(n)$ by \eqref{small}. Thus $m\le ny_{f(n)}/x$. Conversely,
for each $m$ counted on the right-hand side of \eqref{count}, we have
$m\le y$ and $f(n/m)=f(n)$. So $n/m\in\cC$, proving our claim.

Let $\cG$ be the set of integers $n\in[\eps x,x]$ satisfying
\eqref{small} and \eqref{manyp}. If $n\in\cG$ and $f(n)=j$, it follows
from \eqref{count} that
\[
 d(\cF\cup\cC,n)\le|\cF|+y_j.
\]
On the other hand, for $j\ge1$, all the primes counted in the $j$th
inequality of \eqref{manyp} occur on the right-hand side of \eqref{count},
since $n/x\ge\eps$. Hence
\[
 d(\cF\cup\cC,n)>R(1+|\cF|+y_{j-1}).
\]
Consequently, \eqref{increase} holds whenever $n,n+1\in\cG$ and
$f(n)<f(n+1)$. Since $|\cG|\ge(1-5\eps)x$, by Lemma~\ref{order} the
number of exceptions to \eqref{increase} is at most
$2\cdot5\eps x+2\eps x=12\eps x$.

By the last assertion of Lemma~\ref{order}, we can also interchange
$n$ and $n+1$ in \eqref{increase}. Starting with $D=1$ and
$\cF=\varnothing$, we apply the above construction successively with
$R=k$ and $\eps=1/(100+k)$, $k=1,2,\ldots$, using \eqref{increase}
for odd $k$ and interchanging $n$ and $n+1$ for even $k$.
After each application we replace $D$ and $\cF$ by $x$ and
$\cF\cup\cC$, respectively.

Let $\cA$ be the union of all the sets $\cC$ thus obtained. Since
$x\in\cC$ at each step, $\cA$ is infinite. All the integers added
after this step are greater than $x$. Hence $d(\cA,n)=d(\cF\cup\cC,n)$
for $n\le x$, where $\cF$ denotes the set chosen before this step.
For any fixed $R\ge1$, letting $k$ tend to infinity through the odd
and even integers, respectively, gives \eqref{both}.
\end{proof}

\section{Proof of Theorem~\ref{equality}}\label{sec:equality}

\begin{proof}
As in the proof of Theorem~\ref{main}, let $\cF\subseteq\{1,\ldots,D\}$
and $0<\eps<1/100$. This time we wish to find an arbitrarily large $x$
and a set $\cC\subseteq(D,x]$ of integers such that
\begin{equation}\label{same}
 d(\cF\cup\cC,n)=d(\cF\cup\cC,n+1)
\end{equation}
for all but at most $15\eps x$ positive integers $n<x$.

Let $\cP$ be the set of all prime divisors of the elements of $\cF$.
For $n\in\N$, let $s(n)$ be the greatest divisor of $n$ composed of
primes in $\cP$, with $s(n)=1$ if no such prime divides $n$.
As usual, let $\Omega(n)$ and $\omega(n)$ denote the numbers of prime
factors of $n$ counted with and without multiplicity, respectively.
Since
\[
 \sum_{n\le x}\Omega(s(n))
 =\sum_{p\in\cP}\sum_{j\ge1}\left\lfloor\frac{x}{p^j}\right\rfloor
 \le x\sum_{p\in\cP}\frac{1}{p-1},
\]
we can fix a positive integer $H$ such that $\Omega(s(n))>H$ for
at most $\eps x$ integers $n\le x$.

Let $L>(H+1)/\eps$ and $z\ge2$ be integers, where $z$ is greater than
every prime in $\cP$. Taking $k=2^L$ in Lemma~\ref{large}, we fix the
corresponding $y$. By the fundamental theorem of arithmetic, the numbers
$\log p$ $(p\le y)$ are linearly independent over the rationals. Thus
by Kronecker's approximation theorem (see also McNamara~\cite[Lemma 2.1]{Mc})
there exists a real number $t>0$ such that
\begin{equation}\label{kr}
 \left\|t\log p-\frac{\ind_{\cP}(p)}{L}\right\|
 <\frac{\eps\log 2}{L\log y}\qquad(p\le y),
\end{equation}
where $\ind_{\cP}$ denotes the characteristic function of $\cP$.

Having fixed $t$, we take $x$ sufficiently large with $x/y>D$. Put
$f(n)=\lfloor L\{t\log n+\alpha\}\rfloor$. As in the proof of
Lemma~\ref{order}, on integrating with respect to $\alpha$ over $[0,1)$,
we can choose $\alpha$ such that
\[
 f(n)>H,\qquad \|L(t\log n+\alpha)\|>\eps
\]
hold simultaneously with at most $((H+1)/L+2\eps)x<3\eps x$ exceptions
$n\le x$. Let $\cG$ be the set of integers $n\le x$ satisfying these
two inequalities and
\[
 \Omega(s(n))\le H,\qquad d(\cB,n)\ge2^L,
\]
where $\cB=\cB(x,y,z)$. By Lemma~\ref{large}, $|\cG|\ge(1-7\eps)x$.

For $n\in\cG$ and $b\in\cB$ with $b\mid n$, we have $n/b\le y$ and
$s(n/b)=s(n)$, since $P^-(b)>z$. It follows from \eqref{kr} that
\[
 \left\|t\log(n/b)-\frac{\Omega(s(n))}{L}\right\|
 <\frac{\eps}{L},
\]
as $\Omega(n/b)\le\log y/\log 2$. Since $f(n)>H\ge\Omega(s(n))$
and $\|L(t\log n+\alpha)\|>\eps$, we get
\begin{equation}\label{shift}
 f(b)=f(n)-\Omega(s(n)).
\end{equation}

We shall choose $\cC$ in such a way that
\begin{equation}\label{power}
 d(\cF\cup\cC,n)=2^{f(n)}\qquad(n\in\cG).
\end{equation}
For this purpose, note that for any positive integer $s$ we have
\begin{equation}\label{identity}
 \sum_{v\mid s}2^{\Omega(v)-\omega(v)}
 =\prod_{p^a\Vert s}\left(1+\sum_{j=1}^a2^{j-1}\right)=2^{\Omega(s)}.
\end{equation}
Let $\cC$ consist of all positive integers $bv\le x$ with $b\in\cB$,
$s(v)=v$ and
\begin{equation}\label{choose}
 d(\cB,b)\le 2^{f(b)+\Omega(v)-\omega(v)}-\ind_{\cF}(v).
\end{equation}
Since $s(bv)=v$, such a representation is unique. Also $bv\ge x/y>D$.

To prove \eqref{power}, let $n\in\cG$ and put $s=s(n)$. Then $bv\mid n$
if and only if $b\mid n$ and $v\mid s$. For each given $v\mid s$, by
\eqref{shift} the right-hand side of \eqref{choose} is the same for all
$b\in\cB$ dividing $n$. It is a nonnegative integer not exceeding
$2^{f(n)}<2^L$. Since $d(\cB,n)\ge2^L$, it follows from \eqref{rank}
that this integer is precisely the number of such $b$ satisfying
\eqref{choose}. Noting that $d(\cF,n)=d(\cF,s)$, by \eqref{identity}
we have
\begin{align*}
 d(\cF\cup\cC,n)
 &=d(\cF,s)+\sum_{v\mid s}
 \left(2^{f(n)-\Omega(s)+\Omega(v)-\omega(v)}-\ind_{\cF}(v)\right)\\
 &=2^{f(n)-\Omega(s)}\sum_{v\mid s}2^{\Omega(v)-\omega(v)}
 =2^{f(n)},
\end{align*}
which proves \eqref{power}.

If $f(n)\ne f(n+1)$, then
$\lfloor L(t\log n+\alpha)\rfloor\ne\lfloor L(t\log(n+1)+\alpha)\rfloor$.
Thus there are at most $Lt\log x+1$ such $n<x$. By \eqref{power}, the
number of exceptions to \eqref{same} is at most
\[
 2(x-|\cG|)+Lt\log x+1\le15\eps x
\]
for all sufficiently large $x$, since $L$ and $t$ are fixed.
We now insert a step of this kind after each pair of steps in the
proof of Theorem~\ref{main}, taking $\eps$ to tend to zero. As before,
after each step we replace $D$ by $x$ and $\cF$ by $\cF\cup\cC$.
The union of the sets $\cC$ has the required properties.
\end{proof}

\section{Proof of Theorem~\ref{primitive}}\label{sec:primitive}

\begin{proof}
It suffices to modify the proof of Theorem~\ref{main} so that at each
step $\cC$ is a nonempty primitive set of squarefree integers all of
whose prime factors are greater than $D$. In fact, starting with the
empty set, no element chosen at one step can then divide any element
chosen at a later step.

Let $D,\cF,R,\eps$ and $L$ be as in the proof of Theorem~\ref{main}.
Choose pairwise disjoint finite sets $\cP_0,\cP_1,\ldots,\cP_{L-1}$
of primes greater than $D$. Put
\[
 M_j=\sum_{p\in\cP_j}\frac1p,\qquad
 W_j(n)=|\{p\in\cP_j:p\mid n\}|.
\]
Since $\sum_p1/p$ diverges, we may choose these sets successively so that
$M_j>4L/\eps$ for all $j$ and
\begin{equation}\label{sep}
 \frac{M_j}{2}>R(1+|\cF|+2M_{j-1})\qquad(1\le j<L).
\end{equation}
By \eqref{var}, the inequalities
\begin{equation}\label{pcount}
 M_j/2\le W_j(n)\le2M_j\qquad(0\le j<L)
\end{equation}
hold simultaneously except for a set of density at most
$\sum_{j=0}^{L-1}4/M_j<\eps$.

Take an integer $z$ greater than all the primes in the sets $\cP_j$
such that $\sum_{m>z}m^{-2}<\eps$. By Lemma~\ref{large} with $k=1$
we fix $y$. Applying Lemma~\ref{order}, we take $x$ sufficiently large
with $x/y>D$. Let $\cB=\cB(x,y,z)$ and let $\cB_1$ be the set of
squarefree integers $b\in\cB$ for which $d(\cB,b)=1$. Put
\[
 \cC=\{bp:b\in\cB_1,\ p\in\cP_{f(b)},\ bp\le x\}.
\]
Each element $bp$ of $\cC$ is squarefree and $p$ is its only prime
factor not exceeding $z$. If $bp\mid b'p'$ for two such elements,
then $p=p'$ and $b\mid b'$. Since $d(\cB,b')=1$, we have $b=b'$.
Thus $\cC$ is primitive.

Let $\cG$ be the set of positive integers $n\le x$ satisfying
\eqref{small}, \eqref{pcount} and $d(\cB,n)\ge1$, and such that
$p^2\nmid n$ for any prime $p>z$. By Lemmas~\ref{order} and~\ref{large},
for sufficiently large $x$ we have
\[
 x-|\cG|\le 2\eps x+2\eps x+3\eps x+\sum_{p>z}\frac{x}{p^2}
 <8\eps x.
\]
For $n\in\cG$, all the divisors of $n$ belonging to $\cB$ are squarefree.
Thus by \eqref{rank} exactly one of them, say $b$, belongs to $\cB_1$.
Since $n/b\le y$, we have $f(b)=f(n)$ by \eqref{small}. Noting that
$(b,p)=1$ for $p\in\cP_{f(b)}$, we obtain
\[
 d(\cC,n)=W_{f(n)}(n).
\]
In particular, $\cC$ is nonempty. It follows from \eqref{sep} and
\eqref{pcount} that \eqref{increase} holds if $n,n+1\in\cG$ and
$f(n)<f(n+1)$. Thus there are at most $18\eps x$ exceptions.
As in the proof of Theorem~\ref{main}, we interchange $n$ and $n+1$
at every other step, obtaining \eqref{both}.

Finally, for each fixed $u\ge2$, only finitely many elements of
$\cA$ have a prime factor not exceeding $u$. Hence
\[
 \ud(\cA)\le\prod_{p\le u}\left(1-\frac1p\right).
\]
Letting $u$ tend to infinity, we get $d(\cA)=0$.
\end{proof}

\section*{AI disclosure}
ChatGPT (OpenAI) assisted in developing the proofs presented in this paper.
It was also used to proofread the manuscript.

\end{document}